\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{needspace,fancyhdr,xcolor}
\definecolor{ink}{RGB}{28,67,94}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink]{hyperref}
\hypersetup{pdftitle={A common growth dichotomy for the integer-height fields of tetration},pdfauthor={Etsuo Kato},pdfkeywords={Tetration, Lie algebra growth, differential algebraicity, vector fields on the line, integer partitions}}
\newcommand{\statement}[1]{\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent\textbf{#1}\enspace\ignorespaces}
\title{\bfseries\LARGE A common growth dichotomy for the\\integer-height fields of tetration}
\author{Etsuo Kato}
\date{4 January 2027}
\begin{document}
\maketitle
\begin{abstract}

For each finite set of at least two positive integer heights, consider the real Lie algebra generated by the corresponding left logarithmic derivatives of a smooth interpolation of tetration with a nowhere-zero real analytic height derivative at height one. We prove that the same alternative between polynomially bounded and intermediate growth holds for all these sets. Polynomial boundedness is equivalent to differential algebraicity of the height derivative at one. In the other case the logarithm of the filtered dimension is $\pi\sqrt{2r/3}+O_S(\log r)$ at length $r$, with a leading constant independent of the number of generators. In this second case each pair satisfies precisely the universal identities of two vector fields on the line. The Kirillov--Kontsevich formula proved by Molev gives the exact filtered dimension of the pair. In both cases every set of three or more heights satisfies additional relations. To establish this comparison, we prove directly that the logarithm of the universal homogeneous dimension on $g\ge2$ generators is $\pi\sqrt{2(g-1)r/3}+O_g(\log r)$ in degree $r$, as also follows from Molev's asymptotic formula. The proof combines the classical growth mechanism for a general pair with a single sequence of derivatives common to all the heights. For the normalized Kneser interpolation the result reduces the growth question to a differential-algebraic problem about one function of the base.

\statement{Keywords.} Tetration, Lie algebra growth, differential algebraicity, vector fields on the line, integer partitions.

\end{abstract}
\Needspace{8\baselineskip}
\section{The question}

Let $I\subset(1,\infty)$ be a nonempty open interval. Assume that $K(x,t)$ is smooth near $I\times\mathbb N_{>0}$ and satisfies
\[
K(x,1)=x,\qquad K(x,t+1)=x^{K(x,t)}
\]
near positive integer heights. We require only that $v(x)=\partial_tK(x,1)$ be real analytic and nowhere zero on $I$. With $T_n(x)=K(x,n)$ set
\[
X_n=\frac{\partial_tK(x,n)}{T_n'(x)}\partial_x.
\]
The bracket is $[a\partial_x,b\partial_x]=(ab'-ba')\partial_x$. For a finite set $S$ of positive integers (heights), let $V_S(r)$ be the real span of all bracket words in the $X_i$, $i\in S$, with at most $r$ letters, counting a generator as one letter. Write $\gamma_S(r)=\dim V_S(r)$.

The analytic input here is a function of the base. A real analytic function is \emph{differentially algebraic} (DA) if some nonzero polynomial over $\mathbb R$ vanishes on a finite list of its successive derivatives starting with the function itself. This is equivalent to allowing coefficients in $\mathbb R(x)$, as explained in Section~2. All identities can be tested on any open subinterval.

\statement{Theorem~1.1.} Under the assumptions above, for every finite $S$ with $|S|\ge 2$ the following alternatives hold.

\begin{enumerate}
\item If $v$ is DA, then $\gamma_S(r)=O_{S,v}(r^d)$ for some nonnegative integer $d=d(S,v)$.
\item If $v$ is not DA, then
\[
\log\gamma_S(r)=\pi\sqrt{2r/3}+O_S(\log r)\qquad(r\ge2).
\]
The implied constant is uniform over all such $v$. For each ordered pair of distinct generators, the kernel of evaluation from the free real Lie algebra on two letters is the ideal of identities valid for every pair of smooth vector fields on an interval.

\end{enumerate}
Thus a polynomial bound for even one pair forces polynomial bounds for every finite set. Finite-dimensional algebras belong to the first alternative. No uniform degree in $S$ is asserted.

\statement{Remark~1.2 (generators of the universal identities).} Let $\mathfrak L_g$ be the free real Lie algebra on $g$ letters and let $\mathcal I_g$ be its ideal of identities valid for all $g$-tuples of smooth vector fields on an interval. Evaluation at a point uses only finitely many derivatives of each coefficient. Taylor polynomials realize any such data, so $\mathcal I_g$ is also the ideal of identities of $W_1=\mathbb R[x]\partial_x$. Dotsenko, Petukhov, Wang and Zhang \cite[Theorem~1.1]{dotsenkoEtAl} prove in characteristic zero that all Lie identities of $W_1$ follow from the identity $\operatorname{St}_5=0$, where
\[
\operatorname{St}_5(z_1,z_2,z_3,z_4,b)
=\sum_{\sigma\in S_4}\operatorname{sgn}(\sigma)
[z_{\sigma(1)},[z_{\sigma(2)},[z_{\sigma(3)},[z_{\sigma(4)},b]]]].
\]
Thus $\mathcal I_g$ is the Lie ideal generated by all values of $\operatorname{St}_5$ on elements of $\mathfrak L_g$. Indeed, any auxiliary free letters in a derivation of an identity can be sent to zero while fixing the original $g$ letters. In fact the linear span of these values is already an ideal, since an inner derivation of a value is the sum of the five values obtained by applying the derivation to one input at a time. Dotsenko et al.\ \cite{dotsenkoEtAl} also credit Z. Hao and L. Chen with an independent proof of the Lie identity result.

In Theorem~1.1(2) the entire evaluation kernel for each pair is $\mathcal I_2$. The additional relations in Proposition~4.2 lie outside $\mathcal I_g$. The proofs of Theorem~1.1, Proposition~4.2 and Corollary~4.3 are independent of~\cite{dotsenkoEtAl}.

For a pair of heights, the quadratic criterion \cite[Theorem~2]{katoLie} detects stabilization, and \mbox{\cite[Theorem~1]{katoLie}} gives uniqueness of a possible exceptional pair. Section~10 of \cite{katoLie} asks how fast the filtration grows for a Kneser pair.

Kirillov and Kontsevich \cite{kirillovKontsevich} and Kirillov, Kontsevich and Molev \cite[Part II]{kkm} studied general pairs on the line. Both the general-position criterion for a straightened pair with algebraically independent derivatives \cite[$\mathsection$2.1, p.~141]{kkm} and the logarithmic asymptotic for a general pair \mbox{\cite[p.~151]{kkm}} are classical. Kirillov and Kontsevich \cite{kirillovKontsevich} conjectured the bihomogeneous dimension formula, and Molev \cite{molevFormula} proved it. Appendix~A supplies the reduction indicated in \cite{molevFormula}, showing how the Lie algebra formula follows from \cite[Lemma~1]{molevFormula} alone once one has the polynomial model of \cite{kkm}. For the universal quotient on $g\ge2$ generators on the line, Molev \cite[Theorem~1, $m=1$]{molevGrowth} obtained the exponent $1/2$ for the ratio of the double logarithm of the homogeneous dimension to the logarithm of the degree. Molev subsequently identified the multilinear component of degree $r$ with the degree-$(r-1)$ harmonic polynomials for the symmetric group \mbox{\cite[Theorem~1]{molevStructure}}. See also \cite[Theorem~7.1]{dotsenkoEtAl} with $p=1$. Polarization recovers repeated letters by taking invariants under permutations within each block of equal letters. Indeed, identifying each block after full polarization multiplies the original polynomial by the product of the block factorials, and the reverse operation sums the permutations within blocks.

Molev \cite[Corollary~2]{molevStructure} gives an exact multidegree formula that specializes to the pair formula underlying Corollary~4.1. For fixed $g$, \cite[Corollary~3]{molevStructure} gives the exponential factor and the power of $r$ in the asymptotic formula for $U_g(r)$. These determine the logarithmic estimate (4). We prove (4) directly from jets and partitions, then compare it with the common-multiplier bound to obtain additional relations for every sufficiently large length. Proposition~4.2a estimates the relative error in approximating the universal dimension by a coloured partition count. Corollary~4.2b gives the explicit asymptotic formula with a relative error bound. The comparison that follows corrects the leading constant printed in the English translation of \cite{molevStructure}.

Here the fields share a multiplier. Lemma~2.2 transfers the general-position test to that single function of the base. The remaining factors are DA, so adding heights costs at most a polynomial factor in the upper bound. This gives the same leading constant for every finite set. Sections~3 and 4 prove Theorem~1.1 independently of the exact dimension formula, which we use separately in Corollary~4.1.

\Needspace{8\baselineskip}
\section{Differential fields and a common multiplier}

Work in the field of meromorphic germs at an interior point, with real constants. For an analytic germ $h$, the field generated by all its derivatives has finite transcendence degree over $\mathbb R$ exactly when $h$ is DA. Indeed, take the least order $m\ge0$ for which $h^{(m)}$ is algebraic over the field of its predecessors. Differentiate its minimal polynomial. The coefficient of $h^{(m+1)}$ is its nonzero separant in characteristic zero, so $h^{(m+1)}$ already lies in the field generated through order $m$. This field is then closed under differentiation. The converse follows from algebraic dependence. Including $x$ changes the transcendence degree by at most one, and the same argument over $\mathbb R(x)$ gives the stated equivalence. A finite list of DA functions generates a differential field that is finitely generated as a field, hence of finite transcendence degree. Indeed one can take the union of the finite generating lists just obtained.

\statement{Lemma~2.1 (closure properties).} Analytic DA germs are closed under sums, products, defined analytic quotients, antiderivatives, composition and regular local inversion.

\noindent\textit{Proof.} Sums, products and defined quotients follow from the field description. An antiderivative requires adjoining at most one element. For composition $h\circ g$ with $g$ locally invertible, pull the finitely generated differential field of $h$ back by $g$ and adjoin the field of $g$. The chain rule closes the resulting field under differentiation. For an inverse $g^{-1}$, include the independent variable in the field of $g$ and pull that field back by $g^{-1}$. Differentiation on the pullback corresponds to $(g')^{-1}d/dx$. These arguments apply on a regular subinterval, which suffices by analytic continuation of polynomial identities. In a composition with a nonconstant analytic inner function one may always choose such a subinterval. A constant inner function needs no argument.\nobreak\hfill$\square$

The functions $\exp$ and $\log$ are DA on their real domains.

\statement{Lemma~2.2.} Let $a,b$ be nowhere-zero DA functions with $(b/a)'$ nowhere zero on the interval. In a coordinate $u$ straightening $va\partial_x$, write $vb\partial_x=F(u)\partial_u$. Then $F$ is DA in $u$ if and only if $v$ is DA in $x$.

\noindent\textit{Proof.} Put $f=b/a$. We have $u'=1/(va)$ and $F=f\circ u^{-1}$. If $v$ is DA, Lemma~2.1 gives the assertion. Conversely $F'\ne0$, so $u=F^{-1}\circ f$ is DA whenever $F$ is. Recover $v=1/(au')$.\nobreak\hfill$\square$

Put $L=\log x$ and define
\[
a_0=1,\qquad a_n=\frac{1}{L^n\prod_{k=1}^{n-1}T_k}\quad(n\ge1),
\qquad \Sigma_n=\sum_{k=0}^{n-1}a_k,\qquad w_n=\Sigma_n^{-1}.
\]
As in \cite{katoLie}, we have
\[
X_n=vw_n\partial_x. \tag{1}
\]
For completeness, set $B_n=T_n'$ and $H_n=\partial_tK(x,n)$. Then
\[
B_{n+1}=T_{n+1}(LB_n+T_n/x),\qquad H_{n+1}=LT_{n+1}H_n.
\]
In particular $B_n>0$. Starting from $B_1=1$, $H_1=v$, subtraction gives
\[
\frac{vB_{n+1}}{H_{n+1}}-\frac{vB_n}{H_n}=a_n,
\]
which proves (1) by summation. All the $w_n$ are DA, since the towers are obtained by $T_{n+1}=\exp(LT_n)$.

For $i<j$ the ratio $f=w_j/w_i=\Sigma_i/\Sigma_j$ has positive derivative. Indeed $\Sigma_j/\Sigma_i=1+\sum_{k=i}^{j-1}a_k/\Sigma_i$, and every $\Sigma_i/a_k$ is a sum of strictly increasing positive products $a_m/a_k$ with $m<i\le k$. Each contains a positive power of $L$ and the remaining factors are increasing towers.

\Needspace{8\baselineskip}
\section{Polynomial bounds and a single partition count}

\statement{Lemma~3.1.} A finite list of DA germs belongs to a finitely generated real algebra of meromorphic germs stable under differentiation. There is a filtration $\mathcal A_m$ of this algebra such that
\[
\mathcal A_m \mathcal A_n\subset \mathcal A_{m+n},\qquad D \mathcal A_m\subset \mathcal A_{m+\kappa},\qquad
\dim \mathcal A_m\le \binom{m+q}{q}
\]
for fixed integers $q,\kappa$, with $D=d/dx$.

\noindent\textit{Proof.} Take finite field generators $h_1,\ldots,h_k$ for the differential field as in Section~2, including the given germs. Express each $Dh_i$ rationally in them and take a common nonzero denominator $Q$. Adjoin $Q^{-1}$ as one more algebra generator. Its derivative $-Q^{-2}DQ$ is polynomial in the enlarged list as well. Take $\mathcal A_m$ to be the image of polynomials of degree at most $m$ in the $q=k+1$ generators. The product rule gives the asserted derivative bound with $\kappa$ the maximum of zero and the degrees of the derivative expressions minus one.\nobreak\hfill$\square$

\statement{Proof of Theorem~1.1 (upper bounds).} Apply Lemma~3.1 to the finitely many $w_i$ under consideration. When $v$ is DA, include it as well. Coefficients of length $n$ then lie in $\mathcal A_{2n+\kappa(n-1)}$, by induction at each bracket, proving the first alternative with $d=q$ for this enlarged list. Germ dimensions agree with interval dimensions since all coefficients are analytic.

For arbitrary $v$, apply the lemma only to the $w_i$ at a fixed point of $(1,\infty)$. Let $W_n$ be the span of products of $n$ factors $w_i^{(a)}$ with $i\in S$ and total derivative order at most $n-1$. Their germs belong to $\mathcal A_{n+\kappa(n-1)}$. The products are analytic throughout $(1,\infty)$, so the dimension of $W_n$ on any $I$ equals the dimension of this germ space of products. No extension of the auxiliary meromorphic algebra is needed. The product rule puts each coefficient of length $n$ in the sum of the spaces
\[
W_n\prod_{k\ge0}(v^{(k)})^{m_k},
\qquad \sum m_k=n,\qquad \sum k m_k\le n-1.
\]
Each internal node introduces one derivative, which may fall on the algebra factor or on a derivative of $v$. For fixed positive weight $j=\sum k m_k$, the positive indices form a partition of $j$, and $m_0$ is forced. Include $p(0)=1$, where $p$ denotes the partition function. There are at most $r^2$ choices of length and weight. With $q_S$ the number of algebra generators chosen for the $w_i$ alone, we obtain
\[
\gamma_S(r)\le C_S(1+r)^{q_S+2}p(r). \tag{2}
\]
Both $C_S$ and $q_S$ are independent of $v$. By Hardy--Ramanujan \mbox{\cite[(1.41)]{hardyRamanujan}} for unrestricted partitions of positive integers,
\[
p(r)\sim\frac{e^{c_*\sqrt r}}{4\sqrt3\,r},\qquad c_*=\pi\sqrt{2/3}.
\]
Thus (2) gives $\log\gamma_S(r)\le c_*\sqrt r+O_S(\log r)$.

\Needspace{8\baselineskip}
\section{The lower bound, pair dimensions and universal growth}

\statement{Proof of Theorem~1.1 (lower bound and relations).} Assume $v$ is not DA. Take distinct $i,j$ in $S$ in either order. The reverse ratio also has nowhere-zero derivative, since it is the reciprocal of a positive function with positive derivative. By Lemma~2.2 the rectified pair is $\partial_u$, $F\partial_u$ with all $F,F',\ldots$ algebraically independent over $\mathbb R$. Lie words can therefore be evaluated formally using variables $y_k$ and the derivation $\delta y_k=y_{k+1}$. The coefficient bracket is $\{P,Q\}=P\delta Q-Q\delta P$. In particular $y_k$ is obtained as the coefficient of $\operatorname{ad}_{\partial_u}^k(F\partial_u)$ at cost $k+1$.

Fix integers $m\ge1$, $N\ge1$. For a partition of $N$ with parts $1\le b_1\le\cdots\le b_\ell\le m$, start with $P_0=y_m$ and form
\[
P_s=\{y_{b_s-1},P_{s-1}\},\qquad 1\le s\le\ell .
\]
The cost is $m+1+N$. Induction gives
\[
P_\ell=y_{m+\ell}\prod_{s=1}^\ell y_{b_s-1}
+R_\ell,\qquad R_\ell\in\mathbb R[y_0,\ldots,y_{m+\ell-1}]. \tag{3}
\]
At step $s$, differentiating $y_{b_s-1}$ gives index $b_s\le m$, while differentiating the preceding remainder gives indices at most $m+s-1$. The lower factors of the leading term also differentiate to indices at most $m$. Thus only the derivative of $y_{m+s-1}$ supplies $y_{m+s}$, with coefficient as in (3). In a linear relation choose the largest $\ell$ represented. The coefficient of $y_{m+\ell}$ is a sum of distinct monomials indexed by those partitions, forcing their coefficients to vanish. Descend in $\ell$. This proves independence after evaluation at the derivatives of $F$.

For sufficiently large $r$ take $m=\lceil2\sqrt r\,\log r\rceil$ and $N=r-m-1$. Removing the largest part bounds the number of excluded partitions by $\sum_{k=m+1}^N p(N-k)\le Np(N-m-1)$. Since $N-m-1\sim N\sim r$ and
\[
\sqrt N-\sqrt{N-m-1}=\frac{m+1}{\sqrt N+\sqrt{N-m-1}}=(1+o(1))\log r,
\]
the Hardy--Ramanujan formula gives $Np(N-m-1)/p(N)=r^{1-c_*+o(1)}=o(1)$. Thus (3) gives at least $(1-o(1))p(N)$ words of length $r$ with linearly independent values. Since $\sqrt r-\sqrt N=O(\log r)$, we obtain $\log\gamma_S(r)\ge c_*\sqrt r-O(\log r)$. The lower bound and its threshold are independent of both $S$ and $v$. For the finitely many smaller $r\ge2$, use $\gamma_S(r)\ge2$ by the nonconstant ratio, and (2) for the upper bound. Increasing the constant depending on $S$ proves the stated estimate.

For completeness we prove the general-position assertion of \cite[$\mathsection$2.1]{kkm}. By algebraic independence a relation evaluates to the zero polynomial in the $y_k$, so it holds for every straightened pair. Give $y_k$ degree one and weight $k$. A word containing $p$ copies of $\partial_u$ and $q$ copies of $F\partial_u$ has coefficient homogeneous of degree $q$ and weight $p+q-1$, since each bracket adds one differentiation. Only the linear part can contribute weight zero. Its coefficient $\alpha+\beta y_0$ therefore vanishes identically, giving $\alpha=\beta=0$.

For any smooth pair $(X,Y)$ straighten $X$ locally wherever it is nonzero. In the interior of its zero set, evaluation at $(0,Y)$ kills every word of length at least two, since even brackets involving only $Y$ vanish. The linear part is zero as well. Continuity covers the boundary. Conversely every universal identity holds for our pair. This completes the proof of Theorem~1.1.\nobreak\hfill$\square$

\statement{Corollary~4.1 (exact pair dimensions).} Suppose $v$ is not DA and $i\ne j$. For every integer $r\ge1$,
\[
\begin{aligned}
\gamma_{\{i,j\}}(r)&=\sum_{n=1}^r \eta_n,\\
\eta_n&=2p(n-1)+\sum_{k=1}^{n-1}(\sigma(k)-2\tau(k))p(n-k-1),
\end{aligned}
\]
where $\sigma(k)$ and $\tau(k)$ are the sum and number of positive divisors of $k$. In particular,
\[
\gamma_{\{i,j\}}(r)\sim\frac{\sqrt r}{2\sqrt2\,\pi}\exp(c_*\sqrt r).
\]

\noindent\textit{Proof.} Scaling the two fields independently shows that the ideal of universal identities is bihomogeneous. By Theorem~1.1 the images of distinct lengths therefore form a direct sum. The dimension $\eta_n$ at length $n$ is the universal homogeneous dimension. The interval and the line give the same identities by the finite-jet argument of Remark~1.2. Complexification also preserves the dimensions, since the formal coefficient matrices have real entries.

In \cite[$\mathsection$2.6]{kkm} the derivation of (17) uses hypothesis (13) on radicality. Appendix~A proves precisely the dimension statement needed here using \cite[Lemma~1]{molevFormula}. Write $p_j(N)$ for the number of partitions of $N$ into at most $j$ parts, including the empty partition for $N=0$. Put $N=n-1$. Summing (A.1) over the $n+1$ bidegrees gives
\[
\eta_n=(n+1)p(N)-2\sum_{\mu\vdash N}\ell(\mu)
=(n+1)p(N)-2\sum_{k=1}^N\tau(k)p(N-k).
\]
Indeed, a partition of length $\ell(\mu)$ is omitted from $p_j(N)$ for exactly $\ell(\mu)$ indices $0\le j\le n$. Counting partitions with at least $b$ copies of part $a$ gives $p(N-ab)$ when $ab\le N$. Summing over $a,b\ge1$ gives the last equality. Weighting the same count by $a$ gives
\[
Np(N)=\sum_{k=1}^N\sigma(k)p(N-k),
\]
proving the asserted formula, including $\eta_1=2$. These are \cite[(22)--(23)]{kkm} with $\tau$ in place of $d$.

For clarity we also derive \cite[(24)]{kkm}. The mean length of a partition of $N$ equals its mean largest part by conjugation. With $m=\lceil2\sqrt N\log N\rceil$, the fraction having largest part greater than $m$ is at most $Np(N-m-1)/p(N)=N^{1-c_*+o(1)}$ as above. Thus the mean is at most $m+N^{2-c_*+o(1)}=O(\sqrt N\log N)$. Consequently
\[
\eta_n=(n+1)p(n-1)\bigl(1+O(n^{-1/2}\log n)\bigr)
\sim\frac{e^{c_*\sqrt n}}{4\sqrt3}
\]
by \mbox{\cite[(1.41)]{hardyRamanujan}}. For $G_r=\sqrt r\,e^{c_*\sqrt r}$ the mean value theorem gives $G_r-G_{r-1}\sim(c_*/2)e^{c_*\sqrt r}$. Since $G_r$ increases to infinity, Stolz--Cesàro gives the claimed constant $2/(4\sqrt3\,c_*)$.\nobreak\hfill$\square$

\statement{Proposition~4.2 (universal growth and additional relations).} For fixed $g\ge2$, let $U_g(r)$ be the dimension of the homogeneous component of degree $r$ in $\mathfrak L_g/\mathcal I_g$. Then
\[
\log U_g(r)=c_*\sqrt{(g-1)r}+O_g(\log r)\qquad(r\ge2). \tag{4}
\]
If $g=|S|\ge3$, then for every $v$ satisfying the assumptions of Section~1, whether DA or not, the evaluation kernel strictly contains $\mathcal I_g$. For every sufficiently large $r$ there is an additional relation involving only words of length $r$.

\noindent\textit{Proof.} Scaling all fields by the same real parameter separates the length components of an identity as coefficients of a polynomial in that parameter. Thus $\mathcal I_g$ is homogeneous and the quotient inherits the length grading.

\noindent\textit{Formal evaluation.} Put $a=g-1$. Evaluate on $\partial_u$ and $F_c\partial_u$ for $1\le c\le a$, with formal variables $y_k^{(c)}$ for the derivatives of $F_c$. The derivation is $\delta y_k^{(c)}=y_{k+1}^{(c)}$, and the bracket on coefficients is $\{P,Q\}=P\delta Q-Q\delta P$. This formal evaluation has kernel exactly $\mathcal I_g$ (compare \mbox{\cite[Proposition~7.3 and Remark~7.4]{dotsenkoEtAl}}). Indeed, prescribing the finite jets of the $F_c$ by polynomials shows that every universal identity maps to zero. Conversely a formal relation holds locally wherever the first field is nonzero, by straightening. At any point where its coefficient vanishes, add a nonzero constant to that coefficient in a local coordinate and let the constant tend to zero. Evaluation at the point is polynomial in the finite jets, so the relation persists. This argument also covers tuples whose first field vanishes on an open set. Consequently $U_g(r)$ equals the dimension of the span of the resulting coefficient polynomials at length $r$.

\noindent\textit{Upper bound.} As in \cite[(2)--(3)]{molevGrowth}, the coefficient of a word of length $r$ is a sum of monomials of weight $r-1$ and degree at most $r$, with each $y_k^{(c)}$ of weight $k$ and degree one. Indeed, the $r$ leaves supply coefficients $1$ or $y_0^{(c)}$, and each of the $r-1$ brackets contributes one differentiation, which increases weight by one and preserves degree on nonzero terms. The exponents at index zero have at most $(r+1)^a$ choices. The positive indices for colour $c$ form a partition of their total weight $n_c$. Hence
\[
U_g(r)\le (r+1)^a
\sum_{\substack{n_1+\cdots+n_a=r-1\\ n_c\ge0}}
\prod_{c=1}^a p(n_c).
\]
There are at most $r^{a-1}$ summands since the first $a-1$ entries determine the last. By \mbox{\cite[(1.41)]{hardyRamanujan}} and $p(0)=1$, we have $p(n)\le C e^{c_*\sqrt n}$ for all $n\ge0$. Cauchy--Schwarz gives $\sum_c\sqrt{n_c}\le\sqrt{a(r-1)}$, proving the upper estimate in (4).

\noindent\textit{Lower bound.} For sufficiently large $r$, set $m=\lceil2\sqrt r\log r\rceil$ and $N=r-m-1$. Fix integers $N_1,\ldots,N_a$ summing to $N$ and differing by at most one. For each $c$, choose a partition of $N_c$ into parts at most $m$. Sort the combined list of marked parts $(b_s,c_s)$ lexicographically, retaining multiplicities. If there are $\ell$ parts, set
\[
P_0=y_m^{(1)},\qquad P_s=\{y_{b_s-1}^{(c_s)},P_{s-1}\}
\quad(1\le s\le\ell).
\]
The variable $y_k^{(c)}$ is the coefficient of $\operatorname{ad}_{\partial_u}^k(F_c\partial_u)$, of length $k+1$. Thus the word for $P_\ell$ has length $m+1+\sum_s b_s=r$. As in (3),
\[
P_\ell=y_{m+\ell}^{(1)}\prod_{s=1}^\ell y_{b_s-1}^{(c_s)}+R_\ell,
\]
where all indices in $R_\ell$ are at most $m+\ell-1$. At step $s$ only differentiation of the previous highest variable produces index $m+s$, since $b_s\le m$. In a putative relation take the largest $\ell$ present. The coefficient of $y_{m+\ell}^{(1)}$ is a combination of distinct monomials, because the exponent of $y_{b-1}^{(c)}$ records the multiplicity of part $b$ in colour $c$. All coefficients for this $\ell$ vanish. Descending in $\ell$ proves independence.

By conjugation, $p_m(n)$ also counts the partitions of $n$ with largest part at most $m$. Removing one largest part from each excluded partition gives
\[
0\le1-\frac{p_m(N_c)}{p(N_c)}
\le N_c\frac{p(N_c-m-1)}{p(N_c)}.
\]
For fixed $a$, both arguments on the right are asymptotic to $r/a$, and
\[
\sqrt{N_c}-\sqrt{N_c-m-1}
=\frac{m+1}{\sqrt{N_c}+\sqrt{N_c-m-1}}
=(\sqrt a+o(1))\log r.
\]
By \mbox{\cite[(1.41)]{hardyRamanujan}} the right-hand bound is $r^{1-c_*\sqrt a+o(1)}=o(1)$ uniformly over the finitely many colours. Hence
\[
U_g(r)\ge\prod_{c=1}^a p_m(N_c)
=(1-o(1))\prod_{c=1}^a p(N_c).
\]
Since $N_c=N/a+O(1)$, we have $\sum_c\sqrt{N_c}=\sqrt{aN}+O_g(r^{-1/2})=\sqrt{ar}+O_g(\log r)$. Taking logarithms and applying \mbox{\cite[(1.41)]{hardyRamanujan}} again gives $\log U_g(r)\ge c_*\sqrt{ar}-C_g\log r$ for some $C_g>0$. This proves (4) for large $r$. The iterated adjoint of the first letter on the second gives a nonzero value at every length, so the constants can be enlarged to cover the remaining $r\ge2$.

\noindent\textit{Comparison with the height fields.} When $a>1$, combining (4) with the upper bound (2) gives $\log U_g(r)-\log\gamma_S(r)\ge c_*(\sqrt a-1)\sqrt r-C'_S\log r$ for some $C'_S>0$. Thus $U_g(r)>\gamma_S(r)$ for all sufficiently large $r$. Evaluation kills $\mathcal I_g$ and sends the degree-$r$ component of $\mathfrak L_g/\mathcal I_g$ into $V_S(r)$. Its rank is at most $\gamma_S(r)$ even if the images of different degrees overlap. Rank--nullity therefore gives a nonzero class represented by a homogeneous relation of length $r$.\nobreak\hfill$\square$

\statement{Molev's dimension formula.} The following argument is independent of the direct proof above. Write $(q)_j=\prod_{i=1}^j(1-q^i)$, with $(q)_0=1$, and let $p^{(a)}(N)=[q^N](q)_\infty^{-a}$ count ordered $a$-tuples of partitions of total size $N$. For $a=g-1$, $r\ge1$ and a weak composition $\mathbf k=(k_1,\ldots,k_g)$ of $r$, let $b_{\mathbf k}$ denote the dimension in that multidegree. Then
\[
b_{\mathbf k}=[q^{r-1}]\frac{(q)_r}{\prod_{i=1}^g(q)_{k_i}},
\qquad U_g(r)=\sum_{|\mathbf k|=r} b_{\mathbf k}. \tag{5}
\]
Indeed, the line and an interval have the same identities by finite jets, and complexification preserves the ranks of the real coefficient matrices. Thus \cite[Corollary~2]{molevStructure} applies. Its convolution has generating function $(q)_\infty/\prod_i(q)_{k_i}$, since partitions with at most $j$ parts have generating function $1/(q)_j$. Through degree $r-1$ the numerator may be replaced by $(q)_r$. This gives (5), including zero entries by omission of unused letters.

\statement{Proposition~4.2a (relative error).} Fix $g\ge2$ and put $a=g-1$. As $r\to\infty$,
\[
U_g(r)=\binom{r+a}{a}p^{(a)}(r-1)
\left(1+O_g\left(\frac{\log r}{\sqrt r}\right)\right). \tag{6}
\]
\noindent\textit{Proof.} Put $s_i=k_1+\cdots+k_i$. The quotient in (5) telescopes as
\[
\prod_{i=1}^{a}\frac{(q)_{s_i+k_{i+1}}}{(q)_{s_i}(q)_{k_{i+1}}}.
\]
The $i$th factor counts partitions in a rectangle of height $k_{i+1}$ and width $s_i$. Indeed, splitting according to whether a part of size $w$ occurs gives the recursion $R(h,w)=R(h,w-1)+q^wR(h-1,w)$ for the rectangle polynomial, with boundary values $1$ when $hw=0$. The quotient $(q)_{h+w}/((q)_h(q)_w)$ satisfies the same recursion.

Choose independently and uniformly a weak composition of $r$ and an $a$-tuple of partitions of total size $r-1$. The probability that all partitions fit their rectangles is exactly the ratio of the left side of (6) to its main term. Let $M$ be the maximum of the lengths and largest parts of all the partitions, taking both statistics to be zero for the empty partition. If every $k_j\ge M$, all rectangles suffice. Since the composition is independent of $M$, each coordinate satisfies
\[
\Pr(k_j<M\mid M)\le M\frac{\binom{r+a-1}{a-1}}{\binom{r+a}{a}}
=\frac{aM}{r+a},
\]
since the number of compositions with prescribed $k_j$ is largest at zero. Conditional on the partition sizes, each partition is uniform at its own size. The mean length and mean largest part at size $n$ are both $O(\sqrt{n+1}\log(n+2))$ by the partition estimate in the proof of Corollary~4.1. Bounding the maximum by the sum gives $\mathbb E[M]=O_g(\sqrt r\log r)$. A union bound followed by averaging bounds the failure probability by $ga\,\mathbb E[M]/(r+a)$, proving (6). For $g=2$ this recovers the relative estimate for $\eta_r$.\nobreak\hfill$\square$

\statement{Corollary~4.2b (leading constant and relative error).} For fixed $g\ge2$ and $a=g-1$, as $r\to\infty$,
\[
U_g(r)=\frac{a^{(a+1)/4}}{a!\,(4\cdot24^{a+1})^{1/4}}\,
r^{3(a-1)/4}\exp(c_*\sqrt{ar})
\left(1+O_g\left(\frac{\log r}{\sqrt r}\right)\right). \tag{7}
\]
\noindent\textit{Proof.} Barman and Mahatab \cite[Corollary~1.4]{barmanMahatab} attribute the fixed-colour multipartition asymptotic to Murty and explain its relation to Meinardus's theorem. Their ordered tuples allow empty partitions, so with $t=a$ their $p_t(N)$ is our $p^{(a)}(N)$. For fixed $a\ge1$ they give
\[
p^{(a)}(N)=\frac{(a/24)^{(a+1)/4}}{\sqrt2}\,
N^{-(a+3)/4}\exp(c_*\sqrt{aN})\bigl(1+O_a(N^{-1/2})\bigr).
\]
Set $N=r-1$ and substitute into (6). Replacing $\binom{r+a}{a}$ by $r^a/a!$ and $N^{-(a+3)/4}$ by $r^{-(a+3)/4}$ incurs relative errors of order $O_g(r^{-1})$. Since $\sqrt r-\sqrt{r-1}=O(r^{-1/2})$, replacing $N$ by $r$ in the exponential incurs a relative error of order $O_g(r^{-1/2})$. The combined relative error is therefore $O_g(r^{-1/2}\log r)$. Collecting powers gives $a-(a+3)/4=3(a-1)/4$, proving (7).\nobreak\hfill$\square$

\statement{Comparison with Molev.} For $m=g$ and $n=r$, the homogeneous dimension defined on p.~84 of the English translation of \cite{molevStructure} is $U_g(r)$. On p.~85 of that translation, Corollary~3 has numerator \mbox{$(m-1)^{m-1}$} in the prefactor. Formula (7) gives \mbox{$(m-1)^{m/4}$}. The denominator, the power of $r$ and the exponential factor agree. The constants coincide for $g=2$. For $g\ge3$ the printed constant is larger by a factor of $a^{(3a-1)/4}$. The proof above and the check below both use \cite[Corollary~2]{molevStructure} through (5) and (6), without using the prefactor in \cite[Corollary~3]{molevStructure}. Thus for $g\ge3$ the printed prefactor is inconsistent with \cite[Corollary~2]{molevStructure}. The exponent of $m-1$ in the numerator should be $m/4$.

\statement{Check of the leading term.} We recover the leading term of (7) from (6) and ordinary partitions alone. This calculation gives a relative error of $o(1)$. For $a=1$ this follows immediately from (6) and the Hardy--Ramanujan formula \mbox{\cite[(1.41)]{hardyRamanujan}}. For $a\ge2$, write $N=r-1$ and sum $\prod_{i=1}^a p(n_i)$ over nonnegative $n_i$ with sum $N$. Put $x_i=(n_i-N/a)/N^{3/4}$, so $x_a=-\sum_{i<a}x_i$. For $0<t\le N$ the second derivative of $\sqrt t$ is at most $-1/(4N^{3/2})$. Taylor's inequality at $N/a$ and continuity at zero give
\[
\sum_i\sqrt{n_i}\le\sqrt{aN}-\tfrac18\sum_i x_i^2.
\]
Since there are only polynomially many summands, the bound $p(n)\le C\exp(c_*\sqrt n)$ shows that the terms with $\max_i|x_i|>\log N$ contribute less than $N^{-B}\exp(c_*\sqrt{aN})$ for every fixed $B>0$ and all sufficiently large $N$.

For $\max_i|x_i|\le\log N$, expansion to second order has total remainder $O_a(N^{-1/4}\log^3 N)$. Since $n_i\sim N/a$ uniformly, \mbox{\cite[(1.41)]{hardyRamanujan}} gives, with $\lambda=c_*a^{3/2}/8$,
\[
\prod_i p(n_i)=(1+o(1))\left(\frac{a}{4\sqrt3\,N}\right)^a
\exp\left(c_*\sqrt{aN}-\lambda\sum_i x_i^2\right)
\]
uniformly there. The first $a-1$ coordinates form a translated grid of mesh $N^{-3/4}$. After multiplication by the cell volume, the Gaussian sum tends to the integral over $\mathbb R^{a-1}$ by convergence on compact sets and the integrable Gaussian tail (bound each cell by a constant times a Gaussian with half the exponent). The quadratic form has matrix $I+\mathbf1\mathbf1^{\mathsf T}$ of determinant $a$. Hence
\[
p^{(a)}(N)\sim
\left(\frac{a}{4\sqrt3\,N}\right)^a
e^{c_*\sqrt{aN}} N^{3(a-1)/4}
\frac{1}{\sqrt a}\left(\frac{\pi}{\lambda}\right)^{(a-1)/2}.
\]
With $\binom{r+a}{a}\sim r^a/a!$ and $\sqrt r-\sqrt N=o(1)$, (6) gives the leading term in (7).\nobreak\hfill$\square$

\statement{Corollary~4.3 (first universal relations).} Let $\rho(g)$ be the least length of a nonzero homogeneous element of $\mathcal I_g$. Then
\[
\rho(2)=8,\qquad \rho(3)=6,\qquad \rho(g)=5\quad(g\ge4).
\]
For a pair of heights with $v$ not DA, the space of relations at length eight is three-dimensional, and every shorter relation follows from the Lie axioms.

\noindent\textit{Proof.} For two letters the universal homogeneous dimensions, as verified below, are
\[
2,\ 1,\ 2,\ 3,\ 6,\ 9,\ 18,\ 27
\]
through length eight. The corresponding free Lie dimensions agree through length seven and equal $30$ at length eight, giving a three-dimensional space of relations there. To see the free dimensions, write $\phi_g(n)$ for the degree-$n$ dimension of the free Lie algebra on $g$ letters. Its enveloping algebra is the tensor algebra, so the Poincaré--Birkhoff--Witt theorem gives the first equality below and logarithmic differentiation gives the second.
\[
\prod_{n\ge1}(1-t^n)^{-\phi_g(n)}=(1-gt)^{-1},
\qquad \sum_{d\mid n}d\,\phi_g(d)=g^n.
\]

For completeness, the universal dimensions above can be checked without the general formula used in Corollary~4.1. Take independent jets $a_j,b_j$ of the two coefficients and let $D$ raise each jet index by one as a derivation. Start with $\mathcal B_1=\{a_0,b_0\}$. For $n=2,\ldots,8$, row-reduce the following polynomials in the monomial basis and retain the nonzero rows as $\mathcal B_n$:
\[
\{cDP-PDc:c\in\{a_0,b_0\},\ P\in \mathcal B_{n-1}\}.
\]
Jacobi reduces any word to a sum of brackets with a letter on the left, by expanding $[[A,B],C]=[A,[B,C]]-[B,[A,C]]$ until the left factor is a letter. Thus each step spans the full image. Arbitrary jets through order $n-1$ are realized at a point by Taylor polynomials, so no further relations arise. For clarity, the row counts by the number $k$ of occurrences of the first letter are
\[
\begin{array}{c|rrrrrrrrr}
n\backslash k&0&1&2&3&4&5&6&7&8\\ \hline
1&1&1\\
2&0&1&0\\
3&0&1&1&0\\
4&0&1&1&1&0\\
5&0&1&2&2&1&0\\
6&0&1&2&3&2&1&0\\
7&0&1&3&5&5&3&1&0\\
8&0&1&3&6&7&6&3&1&0
\end{array}
\]
The total at length eight is $27$. The assertion for a non-DA pair now follows from Theorem~1.1(2).

\noindent\textit{Lower bounds.} Independent scaling separates multidegrees. By the two-letter calculation it remains to exclude identities involving at least three letters through length four, and those involving exactly three letters at length five. The possible positive multiplicities, up to permutation, are
\[
(1,1,1),\quad(2,1,1),\quad(1,1,1,1),\quad(3,1,1),\quad(2,2,1).
\]
The first two cases reduce to the third. Bracket a length-three identity with a fresh letter, or polarize the repeated letter in the second case. Nonzero elements stay nonzero, by the associative expansion in the first case and by identifying the two polarized letters in the second, which recovers twice the original element. In the latter case take the coefficient of $\lambda\mu$ after substituting $\lambda X+\mu Y$ for the repeated letter, with $X,Y$ fresh.

In each remaining case choose a letter $X_0$ occurring once. A spanning list consists of
\[
\operatorname{ad}_{X_{i_q}}\cdots\operatorname{ad}_{X_{i_1}}X_0
\]
with $(i_1,\ldots,i_q)$ running through the distinct permutations of $123$, $1112$ or $1122$, respectively. Indeed, move the subtree containing $X_0$ to the right and use $\operatorname{ad}_{[A,B]}=[\operatorname{ad}_A,\operatorname{ad}_B]$ recursively on the other subtree. Evaluate $X_j=e^{t_j u}\partial_u$ at the level of fields and take the coefficient of the resulting word at $u=0$. Since $[e^{pu}\partial_u,e^{su}\partial_u]=(s-p)e^{(p+s)u}\partial_u$, the entry for this word is
\[
\prod_{h=1}^q\left(t_0+\sum_{j=1}^{h-1}t_{i_j}-t_{i_h}\right).
\]
With columns in increasing lexicographic order, the following rows $(t_0,t_1,\ldots)$ give the indicated determinants by direct substitution.
\[
\begin{array}{c|l|r}
\text{indices}&\text{rows in order}&\det\\ \hline
123 &(0,0,0,1),(0,0,1,0),(0,0,1,-1),&\\
&(0,1,0,0),(0,1,0,-1),(0,1,-1,0)&-16\\ \hline
1112&(0,0,1),(0,1,2),(1,0,0),(1,0,-1)&-12\\ \hline
1122&(0,1,-1),(0,1,2),(1,0,0),&\\
&(1,0,-1),(1,0,2),(1,1,-1)&-6912
\end{array}
\]
Thus the spanning words have independent evaluations in each multidegree. They therefore form bases of sizes $6,4,6$, respectively, and no nonzero identity occurs in these components.

\noindent\textit{Attainment.} The polynomial $\operatorname{St}_5$ in Remark~1.2 vanishes on vector fields by a weight argument. Each coefficient monomial has total derivative order four, with one factor from each input. The first four factors cannot have distinct orders, since $0+1+2+3>4$. Alternation therefore cancels every monomial.

For three letters take $\operatorname{St}_5(x,y,z,[x,y],x)$. In its associative expansion the coefficient of $xxxyyz$ is $1$. To check the coefficient, write $w=[x,y]$. Removing successive outer factors from the left or right of $xxxyyz$ leaves just the orders $(x,z,y,w)$, $(z,x,y,w)$ and $(z,y,x,w)$, listed from outermost to innermost. Before alternation each contributes $-1$, and their permutation signs are $-1,+1,-1$, respectively.

For $g\ge4$, take four distinct letters $x,y,z,z^\prime$. The value $\operatorname{St}_5(x,y,z,z^\prime,x)$ is nonzero, since sending $z^\prime$ to $[x,y]$ gives the nonzero element just exhibited. This proves the last assertion about $\rho$. The minima concern universal identities. A particular tuple may satisfy additional relations at shorter lengths.\nobreak\hfill$\square$

\statement{Computational check.} The accompanying Python script \texttt{Lie-Growth-audit.py} uses integer arithmetic to check the ranks, determinants and alternating words above. It also compares (5) with formal jets in every multidegree through lengths $11,8,7,6$ for $g=2,3,4,5$, respectively, verifies the rectangle counts used in (6) for the same multidegrees, and checks (A.1) against (5) through length $40$.

\Needspace{8\baselineskip}
\section{Consequences and examples}

\statement{Corollary~5.1.} If a single pair generates a finite-dimensional Lie algebra, every finite set has polynomially bounded growth.

\noindent\textit{Proof.} This follows from Theorem~1.1. Alternatively the quadratic criterion of \cite[Theorem~2]{katoLie} gives, for $i<j$, $v^2=P(z)/(w_i z')^2$ with $z=1-w_j/w_i$, where $P$ is a real polynomial of degree at most two. The right-hand side is DA. Taking a local nonzero square root preserves differential algebraicity.\nobreak\hfill$\square$

The polynomial alternative also includes infinite-dimensional pairs. For the pair of heights $(1,2)$ put $f=w_2=L/(1+L)$ and prescribe $v=f^3/f'$. In the coordinate $z=f$ the two fields are $z^3\partial_z,z^4\partial_z$. Writing $E_k=z^{k+1}\partial_z$ gives $[E_k,E_l]=(l-k)E_{k+l}$. At length $n\ge2$, every nonzero word uses both generators, so its index lies between $2n+1$ and $3n-1$. Conversely every index in this range occurs. Start with $[E_2,E_3]=E_5$ and bracket successively with $n-2$ generators, each adding either two or three to the index with a nonzero coefficient. The ranges for $3\le n\le r$ cover all integers from $7$ to $3r-1$. Together with $2,3,5$, these give distinct monomials, hence
\[
\gamma_{\{1,2\}}(r)=3r-4\qquad(r\ge3).
\]
This calculation concerns this particular pair. Theorem~1.1 does not identify the polynomial degrees for different pairs.

For the intermediate alternative take $v(x)=1/\Gamma(x)$. This entire function is positive on $I$. If it were DA there, its reciprocal would be DA by Lemma~2.1, and analytic continuation would contradict Hölder's theorem \cite{holder} for $\Gamma$ over $\mathbb C(x)$. Both positive multipliers above are realized by smooth interpolations as in \cite[Lemma~7.1]{katoLie}.

\statement{The Kneser case.} For the normalized interpolation on $x>e^{1/e}$, \cite[Theorem D]{katoAbel} gives joint real analyticity and $v>0$. By \cite[Theorem~5]{katoLie} all pairs are infinite-dimensional. In particular $\gamma_S(r)\ge r+1$ for $|S|\ge2$, since the nonconstant ratio gives $\gamma_S(1)\ge2$ and equality of two consecutive filtration spaces would give stability under all generator adjoints and hence stabilization by Jacobi. Our result leaves one specific question. Does $x\mapsto\partial_tK(x,1)$ satisfy an algebraic differential equation in the base? The size estimates in \cite[Theorem E]{katoAbel} alone do not decide this. A negative answer gives the same logarithmic asymptotic for every finite set of at least two heights. A positive answer leaves the optimal polynomial degrees to be determined.

\statement{An equivalent single observable.} For this Kneser interpolation, let $A_x$ be the inverse of $t\mapsto K(x,t)$ on its image, normalized by $A_x(1)=0$. Put $\alpha(x)=A_x'(1)$, where the prime denotes differentiation in the argument of $A_x$. Here \cite[Theorem D]{katoAbel} gives the height domain $(-2,\infty)$ and the normalized functional equation in a neighbourhood of zero. These properties go beyond the assumptions of Section~1. Thus $K(x,0)=1$ and the inverse rule gives $\partial_tK(x,0)=1/\alpha(x)$. Differentiating the functional equation at $t=0$ yields
\[
v(x)=x\log x\,\partial_t K(x,0)=\frac{x\log x}{\alpha(x)}.
\]
Hence testing differential algebraicity of $\alpha$ gives exactly the same dichotomy. All derivatives in this last test are with respect to the base.

\statement{Relation to the base derivative.} Justus \cite[$\mathsection$1, (1) and Lemma~8]{justus} studies the derivative of the normalized superlogarithm at a fixed argument. In our notation set
\[
V_x(y)=\left.\frac{\partial}{\partial\beta} A_b(y)\right|_{b=x},
\qquad \beta=\log\log b.
\]
The first orbit value in \cite[Lemma~8]{justus} can be read directly from $A_b(b)=1$. Differentiating this identity, with $db/d\beta=b\log b$, gives
\[
V_x(x)=-x\log x\,A_x'(x)=-\frac{x\log x}{v(x)}=-\alpha(x).
\]
Here $A_x'(x)=1/v(x)$ by inversion at height one. Thus our question is equivalently whether the diagonal function $x\mapsto V_x(x)$ is DA. The cohomological equation in \cite{justus} relates values at $y$ and $x^y$ for fixed $x$. It does not by itself give a differential equation in $x$ for this diagonal. The identity above uses only the normalization and differentiability of the family, independently of the boundary problem in \cite{justus}.

Justus \cite[$\mathsection$6, Theorem~8.6 and $\mathsection$9]{justusSix} also formulates a closed evolution in $\beta$ for a normalized periodic correction $h_\beta$. Its state lies in an infinite-dimensional space of analytic functions. Equation (16) there evolves the entire function and does not by itself yield a finite-order algebraic differential equation for the scalar $v(x)$.

\appendix
\Needspace{8\baselineskip}
\section{The bihomogeneous formula and the role of Molev's lemma}

Let $b_{k,\ell}$ denote the universal dimension with $k$ occurrences of the first letter and $\ell$ of the second. We first derive the classical formula from (5). A second proof connects \cite[Theorems~2 and 3]{kkm} to \cite[Lemma~1]{molevFormula} and makes explicit where Molev's degree bound enters.

\statement{Proposition~A.1 (Kirillov--Kontsevich formula, proved by Molev \cite{molevFormula}).} For $k,\ell\ge0$ with $k+\ell\ge1$, put $\nu=k+\ell-1$. Then
\[
b_{k,\ell}=p_k(\nu)+p_\ell(\nu)-p(\nu). \tag{A.1}
\]

\statement{Derivation from (5).} In a $k$ by $\ell$ rectangle we must exclude partitions with more than $k$ parts and those with largest part greater than $\ell$. These exclusions are disjoint at size $\nu$, since both together require at least $k+\ell+1$ boxes. Conjugation therefore gives
\[
b_{k,\ell}=p(\nu)-\bigl(p(\nu)-p_k(\nu)\bigr)-\bigl(p(\nu)-p_\ell(\nu)\bigr),
\]
which simplifies to (A.1).\nobreak\hfill$\square$

\statement{Proof using Molev's lemma.} The two axes follow directly from the one-generator algebra. For $\ell=1$, the only word up to sign and zero is the iterated adjoint of the first letter on the second, with nonzero formal value. This gives (A.1) also in that case. We use symmetry $b_{k,\ell}=b_{\ell,k}$ throughout.

\noindent\textit{The polynomial model.} We may work over $\mathbb C$ because the matrices of formal jet coefficients have real entries and their ranks are unchanged by complexification. For $\ell\ge2$ let $\mathcal R=\mathbb C[\lambda_1,\ldots,\lambda_\ell]$, $s_1=\sum_i\lambda_i$, and let $J$ be the ideal generated by permutations of
\[
P=\prod_{j=2}^\ell(\lambda_1+\cdots+\lambda_{j-1}-\lambda_j).
\]
Write $\mathcal R_\nu$ and $J_\nu$ for the degree-$\nu$ pieces and use superscript $\mathrm{sym}$ for invariants under all permutations. Then
\[
b_{k,\ell}=\dim J_\nu^{\mathrm{sym}},\qquad \dim \mathcal R_\nu^{\mathrm{sym}}=p_\ell(\nu).
\]
For the first identity, as in \cite[$\mathsection\mathsection$2.2--2.3]{kkm}, straighten the first field and polarize the second in $\ell$ slots. Substituting $e^{\lambda_j u}\partial_u$ in those slots detects all polarized coefficients at zero, since the finite jets $(1,\lambda,\ldots,\lambda^\nu)$ span by Vandermonde interpolation. By Jacobi, left-nested words span. Up to sign we can start with the second letter, then insert runs of the first letter between successive second letters and after the last one. Bracketing with the first field multiplies the exponential coefficient up to sign by the current partial sum of frequencies. Each new second letter contributes the corresponding factor of $P$ up to sign. Thus polarization gives symmetrizations of $P$ times degree-$k$ monomials in the partial sums. These sums are independent linear coordinates, and averaging over permutations gives exactly $J_\nu^{\mathrm{sym}}$. The second identity follows from the monomial symmetric basis.

\noindent\textit{Upper bound.} Assume $k\ge\ell\ge2$. We spell out the interpolation argument of \cite[$\mathsection\mathsection$2.4--2.5]{kkm} with the condition $\sum_i e_i\ge2$ used in its proof (the inequality printed in \cite[p.~144, (b)]{kkm} is reversed). Set
\[
\mathcal E_\ell=\{e\in\mathbb Z^\ell:e_i\le1,\ \sum_i e_i\ge2\}.
\]
For any ordering, the first partial sum reaching two must move from one to two by adding one. Hence $P$ and all its permutations vanish on $\mathcal E_\ell$. Its orbits are indexed by the partitions of $0,\ldots,\ell-2$ via the deficits $1-e_i$. Write $M_\ell=\sum_{j=0}^{\ell-2}p(j)$.

For each $\nu\ge2\ell-4$, every function on $\mathcal E_\ell$ is the restriction of a homogeneous polynomial of degree $\nu$. Indeed, arrange the chosen point in nonincreasing order, so its first two entries are one. The product of the factors of $P$ with $3\le j\le\ell$ vanishes unless the first two entries are both one, by the first crossing argument. At the chosen ordered point this product is nonzero. Since the entries are nonincreasing, the partial sums first weakly increase and then weakly decrease. From the second term onward their minimum therefore occurs at an endpoint. The second sum is two and the last is at least two. Hence each factor in the product is positive. On this slice the remaining deficits are nonnegative integers of sum at most $\ell-2$. Polynomials of degree at most $\ell-2$ interpolate all data there, since the products $\prod_{i=3}^\ell\binom{1-e_i}{a_i}$ with $\sum a_i\le\ell-2$ form a triangular evaluation matrix with diagonal one when ordered by total degree. Homogenize a point indicator to degree $\ell-2$ with $\lambda_1$, multiply by the preceding product, and raise the degree to $\nu$ with a power of $s_1$. Rescaling gives the required indicator. Averaging now interpolates all orbit data, so
\[
b_{k,\ell}\le p_\ell(\nu)-M_\ell.
\]
For $k\ge\ell-1$, $p(\nu)-p_k(\nu)=M_\ell$ follows by conjugation. Count partitions with largest part greater than $k$. Removing that part leaves an arbitrary partition of size at most $\ell-2$, and its size determines the removed part. This gives the desired upper bound for $k\ge\ell$.

\noindent\textit{Lower bound.} Reduce modulo $s_1$ and set $x_i=\lambda_{\ell+1-i}$ for $1\le i\le\ell-1$. In the quotient $P$ becomes
\[
2(-1)^{\ell-1}x_1\prod_{j=2}^{\ell-1}(x_1+\cdots+x_{j-1}+2x_j).
\]
Permutations fixing $\lambda_1$ give all permutations of the $x_i$. By \cite[Lemma~1]{molevFormula} in $\ell-1$ variables the image of $J$ therefore contains the entire degree-$\nu$ piece for $\nu\ge2(\ell-1)-1=2\ell-3$. For $\ell=2$ this is immediate from the factor $x_1$. This is the only ideal containment we need from \cite{molevFormula}.

Averaging a lift over the symmetric group shows that $J_\nu^{\mathrm{sym}}$ maps onto the invariant part of $(\mathcal R/(s_1))_\nu$. Averaging also shows that this target has dimension $p_\ell(\nu)-p_\ell(\nu-1)$, since the kernel on $\mathcal R_\nu^{\mathrm{sym}}$ is $s_1 \mathcal R_{\nu-1}^{\mathrm{sym}}$. The kernel on $J_\nu^{\mathrm{sym}}$ contains $s_1 J_{\nu-1}^{\mathrm{sym}}$. Thus for $k\ge\ell-1$,
\[
b_{k,\ell}\ge b_{k-1,\ell}+p_\ell(\nu)-p_\ell(\nu-1).
\]
Induct on $\ell$, proving (A.1) for $k\ge\ell$. Start the recurrence at $k=\ell-1$, where $b_{\ell-1,\ell}=b_{\ell,\ell-1}$ is known by induction and equals $p_\ell(2\ell-2)-M_\ell$. Iteration yields $b_{k,\ell}\ge p_\ell(\nu)-M_\ell$, matching the upper bound. The case $k<\ell$ follows by symmetry. This proves (A.1) without assuming \cite[(13)]{kkm}.\nobreak\hfill$\square$

\statement{Relation to Molev's later result.} For $q=m=\ell\ge2$, the ideal $J_{q,m}$ and the set $E_{q,m}$ on p.~86 of the English translation of \cite{molevStructure} are precisely $J$ and $\mathcal E_\ell$. By \cite[Lemma~2]{molevStructure}, the zero set of $J$ is the union of the lines through the origin and the points of $\mathcal E_\ell$. A homogeneous polynomial vanishing on $\mathcal E_\ell$ vanishes on each such line and hence belongs to $\sqrt J$ by the Nullstellensatz. The converse is immediate. Thus the kernel of restriction in degree $\nu$ is $(\sqrt J)_\nu$, which equals $J_\nu$ for $\nu\ge2\ell-4$ by \cite[Lemma~6]{molevStructure}. For $k\ge\ell$ we have $\nu=k+\ell-1\ge2\ell-1$. Interpolation and averaging therefore give $b_{k,\ell}=p_\ell(\nu)-M_\ell$ directly, without assuming that $J$ is radical in all degrees.

\Needspace{7\baselineskip}

\section*{AI use disclosure}
ChatGPT (GPT-6.3 Astra), including Codex, was used to develop and verify the mathematical arguments, investigate prior work, draft and revise the manuscript, and prepare and check the \LaTeX{} source and PDF. Claude Opus 5.6 provided AI review of successive drafts and suggested refinements to the partition estimates, the comparison with the universal quotient, and the discussion of the first universal relations. It also suggested the relative estimate (6), the leading constant in (7) and the rectangle proof of (A.1).

\end{document}